\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{The Stern--Brocot Tree, Farey Sequences, and Ford Circles in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{SternBrocotFarey.lean}, namespace \texttt{SternBrocotFarey}, 1{,}643 lines, 69{,}912 bytes) unifying three classical constructions of elementary number theory and diophantine geometry: the Stern--Brocot tree, Farey sequences, and Ford circles. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~formal fractions $a/b$, the mediant $(a+c)/(b+d)$, the unimodular determinant $\det(a/b, c/d) = bc - ad$, strict mediant ordering $a/b < (a+c)/(b+d) < c/d$, automatic coprimality from unimodular adjacency, and the intermediate-fraction bound ($p \ge a+c$ and $q \ge b+d$ whenever $a/b < p/q < c/d$ and $bc - ad = 1$); (ii)~the Stern--Brocot tree over finite $\{L, R\}$ paths from root bracket $[0/1, 1/0]$, proving unimodularity and coprimality at every node, strict path ordering, path injectivity, a computable fuel-bounded encoder \texttt{encodePath}, and an exact bijection between finite $\{L, R\}$ paths and positive reduced fractions ($a > 0$, $b > 0$, $\gcd(a, b) = 1$); (iii)~Farey sequences $F_n$ constructed inductively by a single-pass mediant insertion operator \texttt{fareyStep}, proving strict sortedness, duplicate-freeness, exact neighbor determinant $bc - ad = 1$, exact neighbor denominator-sum bound $b + d > n$, exact membership characterization $a/b \in F_n \iff 0 \le a \le b \le n \wedge b > 0 \wedge \gcd(a, b) = 1$, the three-term mediant identity, and reflection symmetry; (iv)~a self-contained quotient construction of the rational field $\mathbb{Q}$ in Lean core and the exact Ford circle identity
\[
\left(\frac{a}{b} - \frac{c}{d}\right)^2 + \left(\frac{1}{2b^2} - \frac{1}{2d^2}\right)^2
- \left(\frac{1}{2b^2} + \frac{1}{2d^2}\right)^2
= \frac{(bc - ad)^2 - 1}{b^2 d^2},
\]
yielding non-overlap for distinct fractions, external tangency if and only if $|bc - ad| = 1$, strict separation for $|bc - ad| \ge 2$, and mutual tangency of consecutive Farey neighbors and mediants; and (v)~concrete kernel-verified examples for $F_1, \dots, F_5$ (including $|F_5| = 11 = 1 + \sum_{k=1}^{5} \varphi(k)$), Stern--Brocot paths, and Ford circle tangency and separation. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{abstract}

\noindent\textbf{MSC2020:} 11B57, 11J70.\\
\textbf{Keywords:} Stern--Brocot tree, Farey sequences, Ford circles, mediant, unimodular determinant, Lean~4 formalization.

\section{Introduction}
The mediant operation $(a/b) \oplus (c/d) = (a + c)/(b + d)$ is the common algebraic engine behind three celebrated objects in number theory and geometry: the Stern--Brocot tree \cite{stern1858,brocot1861}, the Farey sequences $F_n$ \cite{farey1816}, and the Ford circles \cite{ford1938}. Every step in these constructions preserves the unimodular determinant $bc - ad = 1$ between adjacent fractions, and from this single invariant follow coprimality, strict ordering, minimality of denominators, completeness of the enumeration of positive reduced rationals, and the exact tangency geometry of Ford circles in the upper half-plane (see also \cite{gkp1994,hardywright2008}).

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{SternBrocotFarey.lean}, namespace \texttt{SternBrocotFarey}) verified directly by the Lean~4.37.1 kernel \cite{moura2021}. Using only Lean's core library---without Mathlib, \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, \texttt{unsafe}, or custom axioms---every result is proved from first principles, including a minimal quotient construction of $\mathbb{Q}$ used to state the unscaled rational Ford circle inequality verbatim. The full \texttt{\#print axioms} transcript of 30 audited declarations is preserved in \texttt{anc/verification.log}.

\section{Fractions, Mediants, and the Unimodular Invariant}
\label{sec:fractions}

We represent a formal fraction by a pair of natural numbers \texttt{Frac} $= \{(a, b) \in \mathbb{N}^2\}$, writing $a/b$. Allowing $b = 0$ permits the right sentinel $1/0$ (representing $+\infty$) at the root of the Stern--Brocot tree without introducing a separate sum type. For $x = a/b$ and $y = c/d$, we define:
\begin{itemize}
\item the \emph{mediant} $\mathrm{mediant}(x, y) = (a + c)/(b + d)$;
\item the \emph{determinant} $\det(x, y) = bc - ad \in \mathbb{Z}$;
\item \emph{positive unimodular adjacency} $\mathrm{Adj}(x, y) \iff bc = ad + 1$ (proved equivalent to $\det(x, y) = 1$ in \texttt{adj\_iff\_det\_eq\_one});
\item cross-multiplication relations $\mathrm{eqv}(x, y) \iff ad = cb$, $\mathrm{lt}(x, y) \iff ad < cb$, and $\mathrm{le}(x, y) \iff ad \le cb$;
\item \emph{reducedness} $\mathrm{Reduced}(x) \iff \gcd(a, b) = 1$ and \emph{positive reducedness} $\mathrm{PosReduced}(x) \iff a > 0 \wedge b > 0 \wedge \gcd(a, b) = 1$.
\end{itemize}

Cross-multiplication avoids division entirely and integrates cleanly with \texttt{omega} and natural-number arithmetic. We establish $\det(y, x) = -\det(x, y)$, $\det(x, x) = 0$, $\det(x, y) = 0 \iff \mathrm{eqv}(x, y)$, $\mathrm{lt}(x, y) \iff \det(x, y) > 0$, trichotomy (\texttt{lt\_or\_eqv\_or\_gt}), and transitivity of \texttt{lt} and \texttt{eqv} across positive intermediate denominators (including the case where the upper endpoint is the sentinel $1/0$).

\begin{lemma}[Mediant Invariance and Ordering]
\label{lem:mediant}
For all formal fractions $x = a/b$ and $y = c/d$:
\begin{enumerate}
\item (\texttt{det\_mediant\_left}, \texttt{det\_mediant\_right}) $\det(x, x \oplus y) = \det(x, y) = \det(x \oplus y, y)$.
\item (\texttt{adj\_mediant\_left}, \texttt{adj\_mediant\_right}) If $\mathrm{Adj}(x, y)$, then $\mathrm{Adj}(x, x \oplus y)$ and $\mathrm{Adj}(x \oplus y, y)$.
\item (\texttt{mediant\_between}) If $\mathrm{lt}(x, y)$, then $\mathrm{lt}(x, x \oplus y)$ and $\mathrm{lt}(x \oplus y, y)$.
\item (\texttt{reduced\_of\_adj\_left}, \texttt{reduced\_of\_adj\_right}, \texttt{mediant\_reduced}) If $\mathrm{Adj}(x, y)$, then $x$, $y$, and $x \oplus y$ are all in lowest terms.
\item (\texttt{eq\_of\_reduced\_eqv}) If $\mathrm{Reduced}(x)$, $\mathrm{Reduced}(y)$, and $\mathrm{eqv}(x, y)$, then $x = y$ literally as pairs.
\end{enumerate}
\end{lemma}
\begin{proof}
Part~(1) is direct expansion: $b(a+c) - a(b+d) = bc - ad$ and $(b+d)c - (a+c)d = bc - ad$. Parts~(2) and~(3) follow immediately from~(1) via the characterizations of \texttt{Adj} and \texttt{lt} in terms of $\det$. For~(4), any common divisor $g$ of $a$ and $b$ divides $bc$ and $ad$, hence divides $bc - ad = 1$ (since $bc = ad + 1$), giving $\gcd(a, b) = 1$; applying this to $y$ and to $(x, x \oplus y)$ yields reducedness of $y$ and $x \oplus y$ without invoking B\'ezout's identity. For~(5), coprimality and cross-multiplication yield $a \mid c$, $c \mid a$, $b \mid d$, and $d \mid b$, so $a = c$ and $b = d$ by antisymmetry of divisibility.
\end{proof}

A single two-line algebraic identity supplies both the Farey neighbor denominator bound and the termination measure for the Stern--Brocot encoder:

\begin{lemma}[Intermediate Fraction Bound, \texttt{between\_adj\_bounds}]
\label{lem:between}
If $\mathrm{Adj}(x, y)$ with $x = a/b$, $y = c/d$, and $z = p/q$ satisfies $\mathrm{lt}(x, z)$ and $\mathrm{lt}(z, y)$, then
\[
a + c \le p \qquad\text{and}\qquad b + d \le q.
\]
\end{lemma}
\begin{proof}
Because $\mathrm{lt}(x, z)$ and $\mathrm{lt}(z, y)$, the integer determinants $u = \det(x, z) = bp - aq$ and $v = \det(z, y) = qc - pd$ both satisfy $u \ge 1$ and $v \ge 1$. Using $\det(x, y) = bc - ad = 1$, we have the exact identities
\[
p = p(bc - ad) = c u + a v \ge c + a
\qquad\text{and}\qquad
q = q(bc - ad) = d u + b v \ge d + b. \qedhere
\]
\end{proof}

\section{The Stern--Brocot Tree and Exact Bijection}
\label{sec:sb}

Let \texttt{Dir} $= \{L, R\}$ and \texttt{Path} $= \mathrm{List}\,\texttt{Dir}$. A \emph{bracket} $B = [\mathrm{lo}, \mathrm{hi}]$ starts at the root bracket $B_0 = [0/1, 1/0]$ (\texttt{rootBracket}), updates by
\[
\mathrm{stepBracket}(B, L) = [B.\mathrm{lo},\, B.\mathrm{lo} \oplus B.\mathrm{hi}],
\qquad
\mathrm{stepBracket}(B, R) = [B.\mathrm{lo} \oplus B.\mathrm{hi},\, B.\mathrm{hi}],
\]
and evaluates along a finite path $p$ by left-to-right folding (\texttt{evalBracket}). The node label at path $p$ is $\mathrm{sbNode}(p) = B.\mathrm{lo} \oplus B.\mathrm{hi}$ where $B = \mathrm{evalBracket}(B_0, p)$.

We maintain the invariant \texttt{ValidBracket}$(B)$: $\mathrm{Adj}(B.\mathrm{lo}, B.\mathrm{hi})$, $B.\mathrm{lo}.\mathrm{den} > 0$, and $B.\mathrm{hi}.\mathrm{num} > 0$. It holds at $B_0$ (since $1 \cdot 1 = 0 \cdot 0 + 1$, $1 > 0$, $1 > 0$) and is preserved by \texttt{stepBracket} via Lemma~\ref{lem:mediant}(2). Consequently, every Stern--Brocot node satisfies:
\begin{itemize}
\item $\det(B.\mathrm{lo}, B.\mathrm{hi}) = 1$ at every bracket (\texttt{sbBracket\_det});
\item $\mathrm{PosReduced}(\mathrm{sbNode}(p))$ (\texttt{sbNode\_pos\_reduced}), i.e., $a > 0$, $b > 0$, and $\gcd(a, b) = 1$;
\item strict descendant ordering (\texttt{sbNode\_lt\_append\_L}, \texttt{sbNode\_gt\_append\_R}): for all paths $p, q$,
\[
\mathrm{lt}(\mathrm{sbNode}(p \mathbin{+\!\!+} L :: q),\, \mathrm{sbNode}(p))
\qquad\text{and}\qquad
\mathrm{lt}(\mathrm{sbNode}(p),\, \mathrm{sbNode}(p \mathbin{+\!\!+} R :: q)).
\]
\end{itemize}

To invert $\mathrm{sbNode}$ constructively, we define a fuel-bounded encoder \texttt{encodeFromFuel} that compares a target fraction $z$ against the current bracket mediant $m = B.\mathrm{lo} \oplus B.\mathrm{hi}$, emits $L$ if $\mathrm{lt}(z, m)$, emits $R$ if $\mathrm{lt}(m, z)$, and terminates with \texttt{[]} otherwise. Setting the initial fuel to $z.\mathrm{num} + z.\mathrm{den}$ yields \texttt{encodePath}$(z)$.

\begin{theorem}[Stern--Brocot Bijection]
\label{thm:sb-bijection}
The map $\mathrm{toPosReduced} : \mathrm{Path} \to \{z : \mathrm{Frac} \mid \mathrm{PosReduced}(z)\}$ given by $p \mapsto \mathrm{sbNode}(p)$ is a bijection with explicit computable inverse $\mathrm{ofPosReduced}(z) = \mathrm{encodePath}(z)$. Specifically:
\begin{enumerate}
\item (\texttt{sbNode\_injective}) If $\mathrm{sbNode}(p_1) = \mathrm{sbNode}(p_2)$ (or even $\mathrm{eqv}(\mathrm{sbNode}(p_1), \mathrm{sbNode}(p_2))$, via \texttt{sbNode\_eqv\_imp\_eq}), then $p_1 = p_2$.
\item (\texttt{sbNode\_encodePath}) For every $z$ with $\mathrm{PosReduced}(z)$, $\mathrm{sbNode}(\mathrm{encodePath}(z)) = z$.
\item (\texttt{existsUnique\_sbPath}) For every $z$ with $\mathrm{PosReduced}(z)$, there exists a unique path $p \in \mathrm{Path}$ such that $\mathrm{sbNode}(p) = z$.
\item (\texttt{sb\_left\_inv}, \texttt{sb\_right\_inv}) $\mathrm{ofPosReduced} \circ \mathrm{toPosReduced} = \mathrm{id}$ and $\mathrm{toPosReduced} \circ \mathrm{ofPosReduced} = \mathrm{id}$.
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), we prove the generalized statement \texttt{evalBracket\_node\_eqv\_imp\_eq} for any valid bracket $B$ by induction on $p_1$ generalizing $B$ and $p_2$. If one path is empty and the other begins with $L$ or $R$, strict descendant ordering contradicts $\mathrm{eqv}$. If one begins with $L$ and the other with $R$, transitivity through the mediant $m$ (which has $m.\mathrm{den} > 0$) gives a strict inequality contradicting $\mathrm{eqv}$. When both share the same head direction $d$, the induction hypothesis applies directly to $\mathrm{stepBracket}(B, d)$.

For~(2), we prove by induction on fuel $f$ that whenever \texttt{ValidBracket}$(B)$, $\mathrm{Reduced}(z)$, $\mathrm{lt}(B.\mathrm{lo}, z)$, $\mathrm{lt}(z, B.\mathrm{hi})$, and
\[
z.\mathrm{num} + z.\mathrm{den} \le m.\mathrm{num} + m.\mathrm{den} + f \qquad (m = B.\mathrm{lo} \oplus B.\mathrm{hi}),
\]
the encoder reaches $z$ exactly. When $f = 0$, Lemma~\ref{lem:between} gives $m.\mathrm{num} \le z.\mathrm{num}$ and $m.\mathrm{den} \le z.\mathrm{den}$, which together with $z.\mathrm{num} + z.\mathrm{den} \le m.\mathrm{num} + m.\mathrm{den}$ forces $m = z$. When $f = f' + 1$ and $z$ turns left (resp.\ right), the new mediant $m'$ satisfies $m'.\mathrm{num} + m'.\mathrm{den} = m.\mathrm{num} + m.\mathrm{den} + (B.\mathrm{lo}.\mathrm{num} + B.\mathrm{lo}.\mathrm{den}) \ge m.\mathrm{num} + m.\mathrm{den} + 1$ (and symmetrically on the right using $B.\mathrm{hi}.\mathrm{num} > 0$), so the fuel invariant decreases to $f'$. If neither strict inequality holds, $\mathrm{eqv}(m, z)$ and reducedness yield $m = z$ by Lemma~\ref{lem:mediant}(5). At $B_0 = [0/1, 1/0]$, every positive $z$ lies strictly between $0/1$ and $1/0$, and $f = z.\mathrm{num} + z.\mathrm{den}$ satisfies the bound trivially. Parts~(3) and~(4) follow immediately from~(1) and~(2).
\end{proof}

\section{Farey Sequences via Inductive Mediant Insertion}
\label{sec:farey}

We define a single-pass mediant insertion operator \texttt{fareyStep}$(n, \ell)$ that inspects each adjacent pair $(x, y)$ in $\ell$ and inserts $x \oplus y$ between $x$ and $y$ precisely when $x.\mathrm{den} + y.\mathrm{den} \le n$. The Farey sequence is then defined recursively by
\[
\mathrm{farey}(0) = [0/1, 1/1],
\qquad
\mathrm{farey}(n + 1) = \mathrm{fareyStep}(n + 1,\, \mathrm{farey}(n)).
\]
Note that $\mathrm{farey}(1) = [0/1, 1/1]$ because $1 + 1 > 1$.

We introduce the adjacent-pair predicate \texttt{AdjPair}$(R, \ell)$ and the inductive invariant \texttt{FareyInv}$(n, \ell)$ asserting: (a)~head $0/1$ and last element $1/1$; (b)~for every adjacent pair $(x, y)$, $\mathrm{Adj}(x, y)$ and $x.\mathrm{den} + y.\mathrm{den} > n$; and (c)~every member $x = a/b \in \ell$ satisfies $a \le b$, $b > 0$, and $b \le \max(n, 1)$.

When stepping from $n$ to $n + 1$, every adjacent pair $(x, y)$ already satisfies $x.\mathrm{den} + y.\mathrm{den} > n$. Hence whenever $x.\mathrm{den} + y.\mathrm{den} \le n + 1$, we have exact equality $x.\mathrm{den} + y.\mathrm{den} = n + 1$. The inserted mediant $m = x \oplus y$ therefore has denominator $n + 1$, satisfies $m.\mathrm{num} \le m.\mathrm{den}$, preserves unimodular adjacency on both sides, and satisfies both $x.\mathrm{den} + m.\mathrm{den} > n + 1$ and $m.\mathrm{den} + y.\mathrm{den} > n + 1$ (since $x.\mathrm{den}, y.\mathrm{den} \ge 1$). Thus a single pass suffices to maintain \texttt{FareyInv}$(n + 1, \mathrm{farey}(n + 1))$ (\texttt{farey\_inv}).

\begin{theorem}[Properties of Farey Sequences]
\label{thm:farey}
For every $n \in \mathbb{N}$:
\begin{enumerate}
\item (\texttt{farey\_sorted}, \texttt{farey\_nodup}) $\mathrm{farey}(n)$ is strictly increasing under $\mathrm{lt}$ (\texttt{List.Pairwise lt}) and contains no duplicate elements.
\item (\texttt{farey\_adj\_det}) Every adjacent pair $(x, y)$ in $\mathrm{farey}(n)$ satisfies $\det(x, y) = 1$.
\item (\texttt{farey\_adj\_den\_sum}) Every adjacent pair $(x, y)$ in $\mathrm{farey}(n)$ satisfies $x.\mathrm{den} + y.\mathrm{den} > n$.
\item (\texttt{mem\_farey\_iff}) If $n \ge 1$, then for every $z = a/b \in \mathrm{Frac}$,
\[
z \in \mathrm{farey}(n) \iff a \le b \;\wedge\; 0 < b \;\wedge\; b \le n \;\wedge\; \gcd(a, b) = 1.
\]
\item (\texttt{farey\_mediant\_of\_adj}) For any three terms $x, y, z$ with $\mathrm{Adj}(x, y)$ and $\mathrm{Adj}(y, z)$ (in particular, any three consecutive elements of $\mathrm{farey}(n)$), $\mathrm{eqv}(y, x \oplus z)$, i.e., $y.\mathrm{num}(x.\mathrm{den} + z.\mathrm{den}) = y.\mathrm{den}(x.\mathrm{num} + z.\mathrm{num})$.
\item (\texttt{mem\_farey\_compl}) If $n \ge 1$ and $a/b \in \mathrm{farey}(n)$, then $(b - a)/b \in \mathrm{farey}(n)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Parts~(1)--(3) follow directly from \texttt{farey\_inv} and transitivity of \texttt{lt}. For~(4), the forward direction combines \texttt{farey\_inv} (with $\max(n, 1) = n$) and Lemma~\ref{lem:mediant}(4). Conversely, if $0 \le a \le b \le n$ and $\gcd(a, b) = 1$, then $0/1 \le z \le 1/1$. By the covering lemma \texttt{chain\_cover}, either $z$ is \texttt{eqv} to some $w \in \mathrm{farey}(n)$---in which case Lemma~\ref{lem:mediant}(5) gives $z = w \in \mathrm{farey}(n)$---or $z$ lies strictly between some adjacent pair $(x, y)$ in $\mathrm{farey}(n)$. In the latter case, Lemma~\ref{lem:between} and~(3) give $b \ge x.\mathrm{den} + y.\mathrm{den} > n$, contradicting $b \le n$. For~(5), $bc - ad = 1$ and $de - cf = 1$ imply $c(b + f) = cb + cf = (ad + 1) + (de - 1) = d(a + e)$. Part~(6) follows from~(4) since $\gcd(b - a, b) = \gcd(a, b)$.
\end{proof}

\section{Rational Field Construction and Ford Circles}
\label{sec:ford}

To state the Ford circle inequality directly over $\mathbb{Q}$ without any library imports, Section~4 of \texttt{SternBrocotFarey.lean} constructs the rational numbers \texttt{Q} as a Lean core \texttt{Quotient} of raw integer-denominator pairs $\mathrm{RawQ} = \{(n, d) \in \mathbb{Z} \times \mathbb{N} \mid d > 0\}$ modulo $n_1 d_2 = n_2 d_1$. We lift addition, subtraction, multiplication, squaring, and the linear order $\le$ (and strict order $<$) to \texttt{Q}, using only \texttt{Quot.sound} and \texttt{propext}.

For a finite fraction $x = a/b$ ($b > 0$), its \emph{Ford circle} $C(a/b)$ has center $(a/b, 1/(2b^2))$ and radius $r(x) = 1/(2b^2)$ (\texttt{fordRadius}). Given two finite fractions $x = a/b$ and $y = c/d$ ($b, d > 0$), we define the squared center distance and squared sum of radii in \texttt{Q}:
\begin{align*}
D^2(x, y) &= \left(\frac{a}{b} - \frac{c}{d}\right)^2 + \left(\frac{1}{2b^2} - \frac{1}{2d^2}\right)^2
&& (\text{\normalfont\texttt{fordDistSq}}), \\
R^2(x, y) &= \left(\frac{1}{2b^2} + \frac{1}{2d^2}\right)^2
&& (\text{\normalfont\texttt{fordRadSumSq}}).
\end{align*}

\begin{theorem}[Ford Circle Identity, Non-Overlap, and Tangency]
\label{thm:ford}
Let $x = a/b$ and $y = c/d$ be formal fractions with $b > 0$ and $d > 0$.
\begin{enumerate}
\item (\texttt{ford\_circle\_int\_identity}) In $\mathbb{Z}$, clearing the denominator $4b^4 d^4$ yields
\[
4(bd)^2(ad - cb)^2 + (d^2 - b^2)^2 - (d^2 + b^2)^2
= 4(bd)^2\bigl(\det(x, y)^2 - 1\bigr).
\]
\item (\texttt{ford\_circle\_diff\_eq}) Exactly in \texttt{Q},
\[
D^2(x, y) - R^2(x, y) = \frac{\det(x, y)^2 - 1}{b^2 d^2}.
\]
\item (\texttt{ford\_circle\_nonoverlap}) If $\neg\,\mathrm{eqv}(x, y)$, then $R^2(x, y) \le D^2(x, y)$.
\item (\texttt{ford\_circle\_tangent\_iff}, \texttt{ford\_circle\_tangent\_iff\_pm\_one})
\[
D^2(x, y) = R^2(x, y) \iff |\det(x, y)| = 1 \iff \bigl(\det(x, y) = 1 \;\vee\; \det(x, y) = -1\bigr).
\]
\item (\texttt{ford\_circle\_strict\_sep}) If $|\det(x, y)| \ge 2$, then $R^2(x, y) < D^2(x, y)$.
\item (\texttt{farey\_adj\_ford\_tangent}, \texttt{ford\_circle\_tangent\_mediant}) For every $n \in \mathbb{N}$, all adjacent pairs in $\mathrm{farey}(n)$ have externally tangent Ford circles; moreover, whenever $\mathrm{Adj}(x, y)$, the Ford circle $C(x \oplus y)$ is externally tangent to both $C(x)$ and $C(y)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Using $(u - v)^2 - (u + v)^2 = -4uv$ with $u = d^2$ and $v = b^2$, the vertical-radius terms cancel to $-1/(b^2 d^2)$, while the horizontal term equals $(bc - ad)^2 / (b^2 d^2) = \det(x, y)^2 / (b^2 d^2)$. Both~(1) and~(2) verify this identity directly by algebraic normalization. Since $b^2 d^2 > 0$, the sign of $D^2(x, y) - R^2(x, y)$ in \texttt{Q} equals the sign of the integer $\det(x, y)^2 - 1$: it is $\ge 0$ whenever $\det(x, y) \ne 0$ (giving~(3)), equals $0$ iff $\det(x, y)^2 = 1$ iff $|\det(x, y)| = 1$ (giving~(4)), and is $\ge 3 > 0$ whenever $|\det(x, y)| \ge 2$ (giving~(5)). Part~(6) applies~(4) to \texttt{farey\_adj\_det}, \texttt{adj\_mediant\_left}, and \texttt{adj\_mediant\_right}.
\end{proof}

\section{Concrete Verified Examples}
\label{sec:examples}

Section~5 of \texttt{SternBrocotFarey.lean} defines Euler's totient $\varphi(n) = |\{0 \le k < n \mid \gcd(k, n) = 1\}|$ (\texttt{eulerPhi}) and kernel-checks concrete instances via ordinary \texttt{decide} (with no \texttt{native\_decide}):
\begin{itemize}
\item Exact Farey sequences $F_1$ through $F_5$ (\texttt{farey\_1\_eq}--\texttt{farey\_5\_eq}), in particular
\[
F_5 = \left[\frac{0}{1}, \frac{1}{5}, \frac{1}{4}, \frac{1}{3}, \frac{2}{5}, \frac{1}{2}, \frac{3}{5}, \frac{2}{3}, \frac{3}{4}, \frac{4}{5}, \frac{1}{1}\right],
\]
together with $|F_5| = 11$ (\texttt{farey\_5\_length}) and the totient-sum identity $|F_5| = 1 + \sum_{k=1}^{5} \varphi(k)$ (\texttt{farey\_5\_totient\_sum}).
\item Stern--Brocot node evaluations and round-trip encodings: $\mathrm{sbNode}([]) = 1/1$, $\mathrm{sbNode}([L]) = 1/2$, $\mathrm{sbNode}([R]) = 2/1$, $\mathrm{sbNode}([L, R]) = 2/3$, $\mathrm{sbNode}([R, L]) = 3/2$, $\mathrm{sbNode}([R, L, R]) = 5/3$, $\mathrm{sbNode}([L, R, L, R]) = 5/8$, $\mathrm{sbNode}([R, L, R, L]) = 8/5$, $\mathrm{encodePath}(5/3) = [R, L, R]$, $\mathrm{encodePath}(8/5) = [R, L, R, L]$, and $\mathrm{encodePath}(7/5) = [R, L, L, R]$.
\item Ford circle geometry: external tangency of $C(1/3)$ and $C(1/2)$ (\texttt{ford\_example\_tangent\_third\_half}), tangency of their mediant $C(2/5)$ to both $C(1/3)$ and $C(1/2)$ (\texttt{ford\_example\_tangent\_mediant\_two\_fifths}), and strict separation of $C(1/3)$ and $C(2/3)$ where $|\det| = 3$ (\texttt{ford\_example\_strict\_sep\_thirds}).
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{SternBrocotFarey.lean} (1{,}643 lines, 69{,}912 bytes) were compiled by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} records all 30 \texttt{\#print axioms} checks captured verbatim in \texttt{anc/verification.log}: every declaration depends solely on the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Adjacency $\iff \det = 1$ & \texttt{adj\_iff\_det\_eq\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Left mediant determinant & \texttt{det\_mediant\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
Right mediant determinant & \texttt{det\_mediant\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict mediant ordering & \texttt{mediant\_between} & \texttt{propext, Classical.choice, Quot.sound} \\
Intermediate fraction bound & \texttt{between\_adj\_bounds} & \texttt{propext, Classical.choice, Quot.sound} \\
Coprimality from adjacency & \texttt{reduced\_of\_adj\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
Mediant coprimality & \texttt{mediant\_reduced} & \texttt{propext, Classical.choice, Quot.sound} \\
Reduced equality from \texttt{eqv} & \texttt{eq\_of\_reduced\_eqv} & \texttt{propext, Classical.choice, Quot.sound} \\
SB bracket determinant & \texttt{sbBracket\_det} & \texttt{propext, Classical.choice, Quot.sound} \\
SB node positive \& reduced & \texttt{sbNode\_pos\_reduced} & \texttt{propext, Classical.choice, Quot.sound} \\
SB left-extension ordering & \texttt{sbNode\_lt\_append\_L} & \texttt{propext, Classical.choice, Quot.sound} \\
SB right-extension ordering & \texttt{sbNode\_gt\_append\_R} & \texttt{propext, Classical.choice, Quot.sound} \\
SB path injectivity & \texttt{sbNode\_injective} & \texttt{propext, Classical.choice, Quot.sound} \\
SB encoder correctness & \texttt{sbNode\_encodePath} & \texttt{propext, Classical.choice, Quot.sound} \\
SB unique path existence & \texttt{existsUnique\_sbPath} & \texttt{propext, Classical.choice, Quot.sound} \\
SB bijection left inverse & \texttt{sb\_left\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
SB bijection right inverse & \texttt{sb\_right\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey inductive invariant & \texttt{farey\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey strict sortedness & \texttt{farey\_sorted} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey duplicate-freeness & \texttt{farey\_nodup} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey neighbor determinant & \texttt{farey\_adj\_det} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey denominator sum $> n$ & \texttt{farey\_adj\_den\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey exact membership iff & \texttt{mem\_farey\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey three-term mediant & \texttt{farey\_mediant\_of\_adj} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey reflection symmetry & \texttt{mem\_farey\_compl} & \texttt{propext, Classical.choice, Quot.sound} \\
Ford integer identity & \texttt{ford\_circle\_int\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Ford exact rational diff. & \texttt{ford\_circle\_diff\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Ford non-overlap ineq. & \texttt{ford\_circle\_nonoverlap} & \texttt{propext, Classical.choice, Quot.sound} \\
Ford tangency iff $|bc-ad|=1$ & \texttt{ford\_circle\_tangent\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Farey neighbor Ford tangency & \texttt{farey\_adj\_ford\_tangent} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{SternBrocotFarey.lean} (namespace \texttt{SternBrocotFarey}; verbatim transcript in \texttt{anc/verification.log}). Totals: 30 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 0 using \texttt{sorryAx}, and 0 using custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.


\begin{thebibliography}{9}
\bibitem{farey1816}
J.~Farey, ``On a curious property of vulgar fractions,'' \emph{Philos. Mag.}, vol.~47, pp.~385--386, 1816.
\bibitem{stern1858}
M.~A. Stern, ``\"Uber eine zahlentheoretische Funktion,'' \emph{J. Reine Angew. Math.}, vol.~55, pp.~193--220, 1858.
\bibitem{brocot1861}
A.~Brocot, ``Calcul des rouages par approximation, nouvelle m\'ethode,'' \emph{Rev. Chronom\'etrique}, vol.~3, pp.~186--194, 1861.
\bibitem{ford1938}
L.~R. Ford, ``Fractions,'' \emph{Amer. Math. Monthly}, vol.~45, no.~9, pp.~586--601, 1938.
\bibitem{gkp1994}
R.~L. Graham, D.~E. Knuth, and O.~Patashnik, \emph{Concrete Mathematics}, 2nd~ed., Addison-Wesley, 1994.
\bibitem{hardywright2008}
G.~H. Hardy and E.~M. Wright, \emph{An Introduction to the Theory of Numbers}, 6th~ed., Oxford University Press, 2008.
\bibitem{moura2021}
L.~de Moura and S.~Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}